\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{fvextra}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareUnicodeCharacter{00B7}{$\cdot$}
\DeclareUnicodeCharacter{2295}{$\oplus$}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{03C3}{$\sigma$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2194}{$\leftrightarrow$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{21AA}{$\hookleftarrow$}
\newcommand{\KrullAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\bin}[2]{\tbinom{#1}{#2}}
\begin{document}
\title{No layered permutation maximizes 1423 in reverse double lists for $n\ge 10$}
\hypersetup{pdftitle={No layered permutation maximizes 1423 in reverse double lists for n >= 10},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 4, 22 December 2026}

\maketitle

\begin{abstract}
Krull, Pudwell, Redmon and Reimer-Berg conjectured that some layered
permutation maximizes the number of occurrences of $1423$ in a reverse
double list at every size. We prove that no layered permutation does so
for any $n\ge10$. At $n=10$, a single adjacent swap raises the layered
maximum of $294$ to $296$ occurrences. In general, an exact formula for
the gain from such a swap, together with a formula for the contribution
of each layer, gives a strict improvement over every composition of $n$.
We formalize the proof in Lean~4.
\end{abstract}

\section{Definitions and the conjecture}

We follow \cite{krull}. Let $S_n$ be the set of permutations of
$[n]=\{1,\dots,n\}$. For $\pi\in S_n$, $\pi^r$ denotes the reverse of
$\pi$ (p.~238). Following Anderson, Diepenbroek, Pudwell and Stoll \cite{stoll}, the
set of reverse double lists on $n$ letters is (p.~240)
\[
R_n=\{\pi\pi^r : \pi\in S_n\}.
\]
A word $w=w_1\cdots w_\ell$ contains a pattern $\tau\in S_m$ if there
are indices $1\le i_1<\cdots<i_m\le\ell$ such that for all
$1\le a,b\le m$, $w_{i_a}<w_{i_b}$ if and only if $\tau_a<\tau_b$; such
an index $m$-tuple is an occurrence of $\tau$ in $w$ (p.~239). Write
$\mathrm{occ}_\tau(w)$ for the number of occurrences of $\tau$ in $w$,
and let $R_n(\tau)=\max_{w\in R_n}\mathrm{occ}_\tau(w)$; a word
attaining it is called $\tau$-optimal (p.~240). A permutation is
layered if it lies in $S_n(231,312)$, that is, if it avoids both $231$
and $312$ (p.~240; see also Section~3.2, p.~252); equivalently it is a
direct sum of decreasing blocks $J_{s_1}\oplus\cdots\oplus J_{s_k}$ for
a composition $(s_1,\dots,s_k)$ of $n$, where $J_m=(m,m-1,\dots,1)$
and $\oplus$ denotes the direct sum of permutations.

For the pattern $1423$, the paper reports, based on experimental data,
that $\pi\pi^r$ with $\pi=1\oplus J_{\,n-2}\oplus 1$ (printed as
$1\oplus J_{\,n-1}\oplus 1$ in \cite{krull}) is $1423$-optimal for
$4\le n\le 9$. For $n<4$, every permutation is optimal since there are
fewer than four distinct letters. The paper notes that for sufficiently
large $n$ there are layered permutations with
more than three layers and with longer first and last layers that do
better. It then conjectures (p.~250),
verbatim:
\begin{quote}
We conjecture that for all $n$ there exists a layered $\pi$ such that
$\pi\pi^r$ is $1423$-optimal, and we conjecture further that as $n$
increases, the number of layers required in a $1423$-optimal reverse
double list should also increase.
\end{quote}
In Section~4 (Future Work), Question~1 (p.~256) asks the same question again: ``Is
$R_n(1423)$ always attained by a layered $\pi$?''

\begin{theorem}\label{thm-main}
Write $F(p)=\mathrm{occ}_{1423}(pp^r)$. For each $n\ge10$ there exists
$p\in S_n$ such that $F(q)<F(p)$ for every layered $q\in S_n$
(\texttt{not\_layered\_optimal\_all}). Equivalently, for each such $n$
and each layered $q\in S_n$ there exists $p\in S_n$ with $F(q)<F(p)$
(\texttt{exists\_better\_of\_layered}).
\end{theorem}

\section{The counterexample at \texorpdfstring{$n=10$}{n=10}}

Take
\[
p_B=(1,\,8,\,7,\,6,\,5,\,4,\,3,\,9,\,2,\,10).
\]
Then $p_B$ is a permutation of $[10]$ and is not layered (it contains
$231$ at positions $2,8,9$, where it takes the values $8,9,2$). A
direct count of index quadruples $a<b<c<d$ with
$w_a<w_c<w_d<w_b$ in the word $w=p_Bp_B^r$ of length $20$ gives
\[
\mathrm{occ}_{1423}(p_Bp_B^r)=296.
\]
The layered permutations of size $10$ are the $2^{9}=512$ direct
sums of decreasing blocks indexed by the compositions of $10$.
Counting $\mathrm{occ}_{1423}(qq^r)$ for all $512$ layered
permutations gives a maximum of $294$. For example, the composition $(1,7,1,1)$ gives
\[
 q=(1,8,7,6,5,4,3,2,9,10),\qquad F(q)=294.
\]
Swapping $2$ and $9$ gives $p_B$. On the letters $\{1,2,9,10\}$,
the initial $1$, either copy of $10$, and the subsequent $2,9$ give
occurrences at $(1,10,12,13)$ and $(1,11,12,13)$ in $p_Bp_B^r$.
In $qq^r$ no $9$ follows a $2$ that follows a $10$. We now compute
the net effect of a boundary swap without enumerating letter sets.

\section{Counting by blocks}
Write $D(u)=uu^r$ (\texttt{rdl}). For a composition $c$ let $P_s(c)$
(\texttt{compPerm} $s$ $c$) take successive intervals of sizes given by
$c$, starting at $s$, and list each in decreasing order. This permutes
the interval of length $\sum c$. Conversely, if a layered permutation
of this interval starts at $k$, all smaller entries must precede every
larger entry by avoidance of $231$, and must decrease by avoidance of
$312$. Removing $k,k-1,\ldots,s$ and repeating gives the composition.
Thus a maximum over the finite list of compositions gives a composition
whose score dominates every layered score (\texttt{bestComposition}).

Let $I,T,C$ count $12,312,1423$, respectively, and let $H(P,Q)$ count
choices of a letter position in $P$ and an increasing pair in $Q$ with
both entries greater than the chosen letter. These are the recursive
counters \texttt{c12}, \texttt{c312}, \texttt{c1423} and \texttt{c12W}.
They scan the first position, counting choices that use it and then
recursing on the tail. In particular, a first letter $x$ contributes
one to $C$ for each $312$ in the tail entirely above $x$; this gives
the index count by induction (\texttt{occ1423\_eq\_c1423}).

Suppose all letters of $P,Q$ are below every letter of $W$. Then
\begin{align*}
 T(PWQ)&=T(W)+|W|I(Q)+T(PQ),\\
 C(PWQ)&=C(W)+|P|T(W)+|W|H(P,Q)+C(PQ).
\end{align*}
Indeed, a mixed $312$ takes only its largest entry from $W$.
A mixed $1423$ takes either its last three entries or just its largest
entry from $W$. These are \texttt{c312\_sandwich} and
\texttt{c1423\_sandwich}.

For a decreasing block $B$ of length $b$ we have
\[
 I(B^r)=\bin b2,\quad H(B,B^r)=\bin b3,\quad
 T(D(B))=2\bin b3,\quad C(D(B))=0.
\]
For $312$ the largest letter must lie in the decreasing half, the last
in the increasing half, and the smallest can lie in either. No smaller
letter can precede that largest letter to form $1423$.
Apply the identities with $P=B$, $Q=B^r$ and $W$ the doubled suffix
of length $2r$. The increments over $T(W)$ and $C(W)$ are respectively
\[
 2r\bin b2+2\bin b3,\qquad bT(W)+2r\bin b3.
\]
Expanding from left to right, each block's increment in $T$ enters
$C$ with coefficient equal to the total length $l$ of earlier blocks.
Hence for $n=\sum c$ and $r=n-l-b$ we obtain
\begin{align*}
 V(n,l,b)&=l(n-l-b)\bin b2+(n-b)\bin b3,\\
 S(c)&=\sum_{\text{blocks }b} V(n,l,b),\qquad F(P_s(c))=2S(c).
\end{align*}
Here $V,S$ are \texttt{halfVal}, \texttt{halfScore}; the last equality is
\texttt{occ1423\_rdl\_compPerm}. Reversing the composition exchanges
$l$ and $r$ at each block, so $S(c^r)=S(c)$ (\texttt{halfScore\_reverse}).

\section{The boundary swap}
Let $c$ consist of a prefix $c_1$, adjacent parts $a,b$, and a suffix
$c_2$. Put $l=\sum c_1$, $r=\sum c_2$ and $q=P_1(c)$. Interchange
the last entry of the $a$-block and the first of the $b$-block to form
$p$. We claim (\texttt{swap\_boundary\_gain}) that
\begin{equation}\label{gain}
 F(p)+(b-1)(b-2)=F(q)+2l(b-1+r).
\end{equation}
For the opening example $a=7$, $l=b=r=1$, so the gain is two.

\begin{proof}
The two-block word $U= P_{1+l}((a,b))$ (\texttt{twoBlock}) has form
$AxyB$, with minimum $x=1+l$ and maximum $y=l+a+b$. Write
$U'=AyxB$. In a word $LxyR$ on $[x,y]$, changing $xy$ to $yx$
affects only subsequences using both positions. It gains one $312$
per entry of $R$ strictly between $x,y$, and loses one $1423$ per
increasing pair of such entries in $R$: the extremes must be the
largest and smallest of the occurrence.

Apply this rule first to $xy$ in the first half of $D(U)$, then in
reverse to $yx$ in the second half. The two right tails are
$BB^ryxA^r$ and $A^r$. After discarding the extremes, the contributions
from $A^r$ cancel. No increasing pair runs from $BB^r$ to $A^r$,
and $BB^r$ has two increasing pairs per choice of two distinct values
(the smaller can come from either half). Thus the changes in $T,C$
are $2(b-1)$ and $-2\bin{b-1}2$, respectively.

Now insert $W=D(P_{1+l+a+b}(c_2))$ between $U$ and $U^r$, and
likewise for $U'$. The count $I((U')^r)$ exceeds $I(U^r)$ by one,
whereas $H(U',(U')^r)=H(U,U^r)$: the new increasing pair starts at
the minimum, and reordering the left argument has no effect.
The sandwich identities therefore add $2r$ to the change in $T$
and nothing to the change in $C$. Finally surround this middle word
by $P_1(c_1)$ and its reverse. The second identity adds $l$ times
the change in $T$ to the change in $C$, proving \eqref{gain}.
\end{proof}

\section{Improving every composition}
\begin{proof}[Proof of Theorem~\ref{thm-main}]
Fix $n\ge10$. We may reverse a composition before improving it since
its score is unchanged. For comparisons between compositions write
$\Delta S$ for the new half-score minus the old one. Splitting a final
part $b$ into $(b-1,1)$ leaves earlier contributions unchanged and gives
\[
 \Delta S=l\bin{b-1}2+(l+1)\bin{b-1}3-l\bin b3=\bin{b-1}3,
\]
where $l=n-b$. This is positive for $b\ge4$.

\paragraph{1. One part.} Split $n$ as above.
\paragraph{2. Two parts.} Place the larger part last. It is at least
$5$, so split it.
\paragraph{3. At least three parts, with an endpoint at least two.}
Place that endpoint last and call it $b$. At the last boundary $l\ge1$
and $r=0$. If $b\le2l+1$, the gain in \eqref{gain} is
$(b-1)(2l-b+2)>0$. Otherwise $b\ge4$, so split it.
\paragraph{4. At least five parts, both endpoints one.}
Orient the composition so the first interior part is at least the last
interior part $b$. Swap immediately before $b$. There are at least three
interior parts, so $l\ge1+b$ and $r=1$. Hence $2lb>(b-1)(b-2)$.
\paragraph{5. Three parts, both endpoints one.}
Replace $(1,m,1)$ by $(1,m-1,2)$. Substitution in $V$ gives, for
$k=m-8\ge0$,
\[
 6\Delta S=(k+7)(k^2+8k+6)>0.
\]
\paragraph{6. Four parts, both endpoints one.}
Write the composition as $(1,a,b,1)$ with $a\ge b$. If $b\le4$,
swap at the middle boundary: $2b>(b-1)(b-2)$. If $a\ge14$, replace
the composition by $(2,a-1,b,1)$. Only the contribution of the second
part changes, and expansion with $k=a-14$ gives
\[
 6\Delta S=(k+13)\bigl(k^2+14k+6+6(a-b)\bigr)>0.
\]
For $5\le b\le a\le13$, use $(1,2,a+b-4,2,1)$. For reproducibility,
the following loop compares the scores for all $45$ pairs:
\begin{Verbatim}[fontsize=\small]
for a = 5,...,13:
    for b = 5,...,a:
        assert S(1,2,a+b-4,2,1) > S(1,a,b,1)
\end{Verbatim}
Only these $45$ pairs require case-by-case evaluation of \texttt{halfScore}
(\texttt{interval\_cases} and \texttt{decide}). Lean also checks the swap
gain separately for $b=1,2,3,4$.

Thus every composition admits a strictly better permutation
(\texttt{exists\_better\_of\_comp}). Applying this to the composition
from \texttt{bestComposition} gives a single permutation beating all
layered permutations, and hence also the pointwise assertion.
\end{proof}

\section{Formalization and scope}
The Lean~4 \cite{lean} proofs with Mathlib \cite{mathlib} are available at
\url{https://github.com/wray-lee/oeis-conjectures-lean}, commit
\texttt{9b9994dc381510c6fe5aabca3daa7d67f85a3f8d}.
The files under \path{Proofs/} have the following line counts.
\begin{center}\small
\begin{tabular}{lr@{\qquad}lr}
\multicolumn{2}{c}{Original proof and check}&\multicolumn{2}{c}{Universal proof and check}\\
\hline
\path{KrullPudwell_Defs.lean}&416&\path{KrullPudwell_UnivComp.lean}&87\\
\path{KrullPudwell_Layered.lean}&101&\path{KrullPudwell_UnivCount.lean}&820\\
\path{KrullPudwell_Count.lean}&83&\path{KrullPudwell_UnivScore.lean}&165\\
\path{KrullPudwell_Main.lean}&15&\path{KrullPudwell_UnivSwap.lean}&292\\
\path{Check/KrullPudwell.lean}&3&\path{KrullPudwell_UnivMain.lean}&323\\
&&\path{Check/KrullPudwell_Univ.lean}&8
\end{tabular}\end{center}
In namespace \texttt{KrullPudwell}, the separate proof of
\texttt{not\_layered\_optimal\_ten} checks $296$ for the witness and
an upper bound of $294$ over the list of $512$ layered candidates
using \texttt{decide +kernel}. It does not require attainment of the
bound. The universal argument uses the block identities instead.
The six new files use no \texttt{set\_option} overrides. For the
size-ten theorem and both forms of Theorem~\ref{thm-main},
\texttt{\#print axioms} reports exactly \KrullAxioms.

The computations reported in \cite[p.~250]{krull} give layered
optimality through $n=9$; we have not formalized those small cases.
For $n\ge10$ the exact maximum and the characterization of the
$1423$-optimal permutations remain open in general. In particular, the
strict comparison does not assert that $p_B$ is optimal.

\section*{Acknowledgments}

This note and the accompanying Lean formalization are primarily
AI-generated (produced with Claude, Anthropic) under the direction of
the responsible person, Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}); no human author is claimed.

\paragraph{Versions.} Version~1 (19 December 2026) is
\href{https://doi.org/10.5281/zenodo.25420519}{10.5281/zenodo.25420519}. Version~2 corrects the
definition of pattern containment, names all four authors of the
reference for reverse double lists, fixes two page references, and
makes the scope of the Lean theorem and several sentences more
precise. Version~3 extends the disproof to every $n\ge10$. Version~4 corrects the arXiv identifier in the mathlib reference.

\end{document}